\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[top=0.83in,bottom=0.81in,left=1.05in,right=1.05in]{geometry}\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{17545B}\definecolor{gate}{HTML}{915323}
\tikzset{fighead/.style={font=\small\sffamily\bfseries,text=ink},
state/.style={circle,draw=ink,fill=white,inner sep=1.5pt,minimum size=.39cm,font=\scriptsize},
detector/.style={state,fill=ink,text=white}}
\usepackage[font=small,labelfont={bf,color=ink},labelsep=period]{caption}
\usepackage[colorlinks=true,linkcolor=teal!55!black,citecolor=teal!55!black,urlcolor=teal!55!black]{hyperref}
\hypersetup{pdftitle={Kinetic tomography from one stationary population},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\one}{\mathbf1}\newcommand{\E}{\mathcal E}\newcommand{\KL}{D_{\rm KL}}
\DeclareMathOperator{\diag}{diag}\DeclareMathOperator{\rank}{rank}\DeclareMathOperator{\Var}{Var}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\Title}{Kinetic tomography from one stationary population}
\title{\Large\bfseries\Title}\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}\date{}
\begin{document}\maketitle
\begin{abstract}
On a known biconnected graph, multiplying both directional rates on each edge by the same edge-specific factor preserves every cycle affinity. If the chain is out of equilibrium, the stationary probability of one fixed vertex, measured across such interventions, determines every rate up to a common clock. The inverse virtually deletes one vertex at a time. Given baseline rate bounds and hidden contexts with specified relaxation, visibility and readout bounds, a linear program extrapolates the deletion limit from positive controls in a range independent of the requested accuracy and confidence. This gives a polynomial bound on the number of independent stationary snapshots. We also construct two driven networks with bounded degree, bounded baseline rates and a full-network additive gap bounded below at each fixed control radius. Their baseline entropies per jump differ by more than 0.05 nats, yet at fixed radius greater than one even adaptive full-state snapshots distinguish them only at exponential cost in the connector length. For this known pair a fixed binary experiment matches the lower bound up to absolute factors at every radius greater than one. With no intervention the stationary laws coincide.
\end{abstract}
\section{The observation and the obstruction}
Suppose that a detector reports only whether a finite-state system occupies state \(o\).
Slowing an edge in both directions does not alter the local preference for one direction.
At equilibrium it does not even change the stationary distribution. On a driven cycle,
however, the stationary currents must rebalance. One can interrogate that change without
ever detecting a jump. The distinction we study is between what this experiment
identifies in exact arithmetic and what a finite number of detector readings can resolve.

Here is a three-state illustration that also explains the role of the hidden dynamics.
Let \(k_{01}=k_{02}=k_{10}=k_{12}=k_{21}=1,\ k_{20}=2\). Slow both edges
incident on \(0\) by \(\epsilon\), and multiply edge \(12\) by \(\gamma\).
Solving the three balance equations at detector \(1\) gives
\[
 f(\epsilon)=\frac{2\gamma+2\epsilon}{7\gamma+5\epsilon}.
\]
The intercept is \(2/7\). A single reading at \(\epsilon\gg\gamma\) instead
approaches \(2/5\). The degree of this rational function is only one, but its transition
scale depends on the relaxation of the \emph{deleted} chain on \(\{1,2\}\).
One needs an appropriate scale, as well as the correct degree, to extrapolate noisy data. Figure~\ref{fig:triangle} shows why.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
  \begin{scope}[shift={(0,0)}]
    \node[anchor=west,fighead] at (-.28,2.04) {Controlled triangle};
    \draw[gate,line width=1.35pt] (.25,.20)--(1.55,1.54)--(2.85,.20);
    \draw[ink,line width=1.25pt] (.25,.20)--(2.85,.20);
    \node[state] at (1.55,1.54) {$0$};
    \node[detector] at (.25,.20) {$1$};
    \node[state] at (2.85,.20) {$2$};
    \node[gate,left] at (.8,.95) {$\epsilon$};
    \node[gate,right] at (2.33,.95) {$\epsilon$};
    \node[below] at (1.55,.16) {$\gamma$};
    \node[anchor=north west,font=\scriptsize] at (-.22,-.58) {Filled state: detector};
  \end{scope}
  \begin{scope}[shift={(4.75cm,.02cm)},x=1.1cm,y=1cm]
    \node[anchor=west,fighead] at (-.1,2.02) {Stationary reading at state 1};
    \draw[thin,gray] (0,0)--(4,0);
    \draw[thin,gray] (0,1.6)--(4,1.6);
    \draw[ink,line width=1.2pt] plot[domain=0:4,samples=81]
        (\x,{14*((2+2*10^(\x-2))/(7+5*10^(\x-2))-2/7)});
    \node[left] at (0,0) {$2/7$}; \node[left] at (0,1.6) {$2/5$};
    \foreach \x/\lab in {0/{10^{-2}},1/{10^{-1}},2/{1},3/{10},4/{10^2}}{
      \draw[gray] (\x,0)--++(0,-.07);
      \node[below,font=\scriptsize] at (\x,-.07) {$\lab$};}
    \node at (2,-.64) {Gate ratio $\epsilon/\gamma$};
  \end{scope}
\end{tikzpicture}
\caption{At the detector the exact response moves between two distinct levels. Only the small-$\epsilon/\gamma$ limit gives the deletion intercept; the high-ratio plateau gives a different reading. The curve is the displayed analytic formula, not sample data.}
\label{fig:triangle}\end{figure}

Let \(G=(V,E)\) be a known finite simple undirected graph with \(n\ge3\) vertices and
\(m\) edges, connected after the deletion of any vertex. Its degrees are \(d_v\)
and maximum degree \(D\). Both directional rates \(k_{ij},k_{ji}\) of every edge are
strictly positive. A setting \(x\in(0,\infty)^E\) changes them to
\(x_{ij}k_{ij},x_{ij}k_{ji}\). Each multiplier is independently set and calibrated.
Diagonals make the generator have row sums zero. The stationary row is \(\pi^x\);
the observation \(f(x)=\pi^x_o\) is either given exactly or estimated from fresh
independent stationary draws of \(\one_{\{X=o\}}\). Write \(r_i=\sum_j k_{ij}\)
and \(\alpha_{ij}=k_{ij}/r_i\). A cycle has affinity the sum of
\(\log(k_{ij}/k_{ji})\) along its chosen orientation. A chain is driven if some affinity
is nonzero. Using natural logarithms, its clock-free entropy in nats per jump is
\begin{equation}\label{entropy}
 \E=\frac{\sum_{\{i,j\}}(F_{ij}-F_{ji})\log(F_{ij}/F_{ji})}
 {\sum_{\{i,j\}}(F_{ij}+F_{ji})},\qquad F_{ij}=\pi_i^{\one} k_{ij}.
\end{equation}
The product in the numerator does not depend on the edge orientation.

\begin{theorem}[Exact inverse]\label{exact}
For every driven rate assignment on \(G\), the function \(f\) on any nonempty
open subset of the positive control orthant determines all \(k_{ij}/r_o\).
With access to arbitrary positive settings, finitely many settings suffice.
At detailed balance \(f\) is constant under all controls. No stationary experiment of
this kind determines \(r_o\).
\end{theorem}

The proof in Section~\ref{local} factors the inverse into local fractional profiles.
Section~\ref{gate} proves that their intercepts are stable at a fixed control range,
and Section~\ref{stable} propagates the errors into rates and entropy. Section~\ref{hard}
gives the opposing example. Its mixing gap is measured on the full graph, while the
upper bound depends on deleted graphs. These are different conditions even for systems
with identical support, bounded degree and no small baseline rate.

\paragraph{Related work.}
An earlier one-sensor result~\cite[Thm.~1]{hidden} recovers a specified cycle affinity
and the response to its controls from a finite table, for generic reference rates even
with a fixed unknown exterior. It does not recover all relative rates. Here the graph
is known and every edge can be controlled; the exact inverse applies to every driven
assignment. Owen, Gingrich and Horowitz~\cite[App.~C]{owen} bound barrier responses
in terms of cycle forcing. Bao and Liang~\cite{bao} relate linear and finite responses
to a given perturbation. Wittenstein, Leibovich and Hilfinger~\cite{witt} infer rates
using stationary pairwise measurements rather than one fixed state.

The Markov chain tree theorem~\cite{at} gives the forward occupation formula;
the all-minors theorem~\cite{chaiken} relates Laplacian minors to directed forests.
Rerooting relates tree weights by path ratios~\cite{cg}, and Maes and Neto\v{c}n\'y
already suppress edges outside a chosen spanning tree by varying symmetric
prefactors~\cite[proof of Prop.~III.1]{maes}. The tree polynomials here have the
spanning trees of a connected graphic matroid as support. Irreducibility for such
multiaffine polynomials with nonzero basis coefficients is classical~\cite[Prop.~4.6]{cosw};
see also~\cite[\S4]{bmw}. These results do not state the one-population rate inverse.
Once distinguishability is known, generic finite sets of exact experiments suffice
by Sontag's analytic identification theorem~\cite[Thm.~2]{sontag}; that theorem
does not establish distinguishability or bound errors for this detector.

Stochastic complementation~\cite{meyer}, positive-denominator rational interval
fitting~\cite{scv,cuyt} and Chebyshev extrapolation~\cite{hoel,krebs} are established
tools. Here the relaxation of the deleted chain sets the positive gate range on which
the intercept is certified. For the contrasting pair in Section~\ref{hard}, the
one-vertex gluing law~\cite[\S4.3]{glue} explains why a component clock is invisible
before the connector is added. Eliminating the connector is a Schur-complement
reduction; see~\cite{kron} for the directed setting. Adaptive change-of-measure
bounds are standard~\cite[Lem.~1]{kcg}. For two hypotheses with the same observation
alphabet, a repeated fixed control can already attain the optimal asymptotic error
exponent~\cite[Prop.~1]{nav}. The point here is that a single binary detector
matches the order of the full-label bound for the specified pair.

\section{What a virtually deleted vertex reveals}\label{local}
Fix \(v\), keep the controls on \(G-v\) fixed, and set \(x_{vj}=\epsilon w_j\).
The hidden generator \(Q\) on \(G-v\) uses those fixed controls and has stationary row
\(\rho\). Put \(u_j=k_{vj}w_j,\ b_j'=k_{jv}w_j\), filling in zeros off the
neighbors, and \(A=\sum_j u_j\). We regard \(u\) as a row and \(b'\) as a column.
The full generator, with \(v\) first, and its stationary row \((\pi_v,g)\) satisfy
\begin{equation}\label{complement}
 \begin{pmatrix}-\epsilon A&\epsilon u\\ \epsilon b'&Q-\epsilon\diag b'\end{pmatrix},
 \qquad
 \pi_v=gb'/A,\quad g(Q+\epsilon R)=0,\quad g\ell=1,
\end{equation}
where \(R=b'u/A-\diag b'\), \(\ell=\one+b'/A\). At \(\epsilon=0\) the latter
two equations specify \(g_0=\rho/(\rho\ell)\), the limit by compactness and
uniqueness. Thus the limiting detector reading is
\begin{equation}\label{profile}
 F_v(w)=
 \begin{cases}
 \rho_o A/(A+\rho b'),&v\ne o,\\
 \rho b'/(A+\rho b'),&v=o .
 \end{cases}
\end{equation}
This is a limit of measured populations, not a hidden-state measurement. Each rooted
spanning tree uses between one and \(d_v\) edges at \(v\). The tree formula (applied to the generator by uniformization) for \(f\)
therefore gives a ratio in \(\epsilon\) of degrees at most \(d_v-1\) after canceling
one factor \(\epsilon\). The denominator at zero is positive because each tree of
\(G-v\) admits a leaf attachment. Any \(2d_v-1\) distinct positive gates determine
the intercept exactly: the cross-product difference of two fits has degree at
most \(2d_v-2\) and vanishes at every gate. No uniqueness of unreduced coefficients
is required.

For \(v\ne o\) normalize the numerator and denominator vectors to sum to one,
so that \(F_v=c_v(\alpha_v\cdot w)/(\beta_v\cdot w)\) with \(c_v=F_v(\one)\).
If the forms are nonproportional, the response determines these normalized vectors:
the two distinct linear factors are coprime. A finite local design giving uniqueness
even when individual coordinates are silent is proved in Lemma~\ref{mixed}.

\begin{lemma}[Visible contexts]\label{visible}
Each vertex of a driven biconnected network belongs to a driven cycle.
At each nonroot vertex, a generic positive hidden context makes the local forms
nonproportional.
\end{lemma}
\begin{proof}
For a vertex outside a driven simple cycle, the two-fan lemma supplies two paths
from it to distinct cycle vertices, disjoint except at their source and meeting the
cycle only at their ends. Passing between their ends along either cycle arc gives two
cycles through the vertex. The difference of their consistently oriented affinities
is the affinity of the original cycle. At least one is driven. For a driven cycle
through \(v\), extend its path with \(v\) removed to a spanning tree of \(G-v\).
First retain only this tree. Its stationary ratios along each edge equal the
directional rate ratios. At the two cycle neighbors \(j\), the values
\(\rho_j k_{jv}/k_{vj}\) differ, or the cycle affinity would vanish. Thus the two
forms in \eqref{profile} are nonproportional in the tree limit. Positivity of the
tree denominator continues this inequality to an open set of strictly positive
controls. Proportionality is a system of polynomial equalities after clearing
the positive stationary denominator, hence is contained in a proper algebraic set.
\end{proof}

\paragraph{Recovering the root.}
After determining the nonroot \(\alpha\) rows, construct a generator on \(G-o\)
with controlled off-diagonal rates \(x_{ij}\alpha_{ij}\) and row-sum-zero diagonals.
Let \(W\) be its stationary row normalized to sum one. The actual deleted
stationary law is \(\rho_i=W_i/(r_i K_o)\), \(K_o=\sum_{i\ne o}W_i/r_i\),
by row rescaling. Define \(A_j^o=W_j\alpha_{jo}\) for \(j\sim o\). Then
\begin{equation}\label{root}
 H(w)=(1/F_o(w)-1)(A^o\cdot w)=K_o\, k_o\cdot w.
\end{equation}
The differences \(H(\one+e_j)-H(\one)\) give the root row up to scale, and
normalizing it gives \(\alpha_o\), even if \(F_o\) is constant in \(w\).

\paragraph{Recovering relative clocks without further readings.}
Compute \(W=W^{(v)}\) from the branching rows on each previously used \(G-v\).
Write \(K_v=\sum_{i\ne v}W_i/r_i,\ A^v_j=W_j\alpha_{jv},\
B_v=\sum_j A^v_j,\ D_v=K_v r_v+B_v\). The same row rescaling gives
\[
 c_v=\frac{W_o(r_v/r_o)}{D_v},\qquad
 \beta_v=\frac{K_vr_v\alpha_v+A^v}{D_v}.
\]
For any coordinate where the contrast is nonzero this yields
\begin{equation}\label{clock}
 D_v=\frac{B_v\alpha_{vj}-A^v_j}{\alpha_{vj}-\beta_{vj}},
 \qquad \frac{r_v}{r_o}=\frac{c_v D_v}{W_o}.
\end{equation}
Multiplication by \(\alpha_{vj}\) finishes the reconstruction. This proves the
positive claim of Theorem~\ref{exact} using Lemmas~\ref{visible} and~\ref{mixed}
in the noiseless case. For a deterministic finite search at each nonroot vertex,
enumerate positive rational contexts until a base reading and one of its single-coordinate
increments give distinct exact intercepts. By Lemma~\ref{visible} the successful
contexts contain a nonempty open set. This termination argument supplies no visibility
margin or search budget in the noisy problem. The tree formula makes \(f\) rational with positive
denominator throughout the positive orthant, so equality on an open subset implies
equality everywhere. Detailed balance persists under symmetric multipliers,
and common clock rescaling leaves each stationary law unchanged. On a graph with an
articulation even separate block clocks can be invisible, as the construction
in Section~\ref{hard} illustrates before the connecting path is added.

\section{Fixed positive gates for an unmeasured intercept}\label{gate}
Assume known baseline bounds \(0<a\le k_{ij}\le b\), and that the chosen
hidden contexts use multipliers in \([1/H,H]\). For each deleted generator assume
a supplied bound
\[
 T_v:=\sup_{\substack{z\one=0\\\|z\|_1=1}}\|zQ^\#\|_1\le T,
 \quad Q Q^\#=Q^\# Q=I-\one\rho,\quad Q^\#\one=0,\quad \rho Q^\#=0.
\]
For example the additive gap \(\lambda\) and least stationary mass \(m_0\)
of that \emph{deleted} generator give
\(T_v\le[1+\frac12\log(1/m_0)]/\lambda\). Here the additive gap is
the infimum of stationary Dirichlet energy divided by variance over nonconstant functions.
Indeed the zero-mass row semigroup has norm bounded by the smaller of \(1\)
and \(m_0^{-1/2}e^{-\lambda t}\) by the stationary weighted \(L^2\) estimate.
Integrate the bound. We use
\[
 B=6bT(1+3b/a),\qquad \bar B=\max(1,B),\qquad 1\le w_j\le3 .
\]
With consistently rescaled input bounds, \(B\) is unchanged by a common clock rescaling.

\paragraph{Single-gate comparison.}
If \(h=g/(g\one)\), \eqref{complement} implies
\(h-\rho=-\epsilon hRQ^\#\). Since every row of \(R\) has zero sum
and norm at most \(2\|b'\|_\infty\), the error in \(h\) is at most
\(2\epsilon\|b'\|_\infty T\). Substituting \(h\) for \(\rho\) in
\eqref{profile} gives the finite-gate reading, whose error is at most
\(B\epsilon\) since \(A\ge a,\ \|b'\|_\infty\le3b\).
A single small gate thus suffices if it can shrink with the precision target.
A grid of positive gates removes that dependence.

\begin{lemma}[Bounded denominator]\label{den}
Set \(r=d_v-1\) and \(\epsilon_0=(4r\bar B)^{-1}\).
The response at \(\epsilon=\epsilon_0 t\) is \(P(t)/q(t)\) where
both degrees are at most \(r\), \(q(0)=1\), and the sum of the absolute values
of the nonconstant coefficients of \(q\) is less than \(1/2\).
\end{lemma}
\begin{proof}
Let \(d_0=\rho\ell\) and \(M=RQ^\#(I-\ell\rho/d_0)\).
Multiplying \eqref{complement} by \(Q^\#\) gives
\(g=(g\one)\rho-\epsilon gRQ^\#\). Multiplication by \(\ell\) eliminates the
unknown \(g\one\), giving \(g(I+\epsilon M)=g_0\). The rows of \(R\) are
supported on the \(d_v\) neighbors, sum to zero and vanish outside these neighbors,
so \(\rank M\le r\). With the maximum-row-sum matrix norm,
\[
 \|M\|_\infty\le 2\|b'\|_\infty T(1+\|b'\|_\infty/A)\le B .
\]
Here \(RQ^\#\one=0\) and \(d_0\ge1\). Consequently this resolvent is
invertible for \(t\in[0,1]\). Put \(q(t)=\det(I+\epsilon_0tM)\).
At most \(r\) eigenvalues are nonzero counting algebraic multiplicities,
and each has modulus at most \(B\). The coefficient sum in question is bounded by
\((1+1/(4r))^r-1<1/2\).
For a rank factorization \(M=UV\), use
\((I+sUV)^{-1}=I-sU(I+sVU)^{-1}V\) and
\(\det(I+sVU)=\det(I+sUV)\). The numerator of every resolvent entry
then has degree at most \(r\), including after a cancellation. Take \(g e_o\)
for the detector in the hidden graph or \(1-g\one\) for the detector at \(v\).
\end{proof}

\begin{theorem}[An intercept interval at fixed range]\label{lp}
For \(r=d_v-1\), \(2r+1\) positive gates in
\([1/(64r^3\bar B),1/(4r\bar B)]\) suffice.
If every reading is accurate to \(\eta\), a pair of linear programs gives an
interval containing \(F_v(w)\) of width at most \(9\eta\).
\end{theorem}
\begin{proof}
Put \(k=2r,\ a_r=1/(4k^2)\). Use Chebyshev--Lobatto nodes on
\([a_r,1]\), ordered increasingly. If \(l_i\) are their cardinal polynomials,
their signs at zero alternate; summing with the alternant of the degree-\(k\)
Chebyshev polynomial gives
\[
 \Lambda=\sum_i|l_i(0)|=T_k((1+a_r)/(1-a_r))
 =\cosh(4r\,\operatorname{artanh}(1/(4r)))\le\cosh(16/15)<2 .
\]
We used \(\operatorname{artanh}u\le u/(1-u^2)\).
Rational interior nodes sufficiently close to these extrema also work:
keep the endpoints, refine the rounding and test \(\sum_i|l_i(0)|\le2\)
in rational arithmetic. Continuity and the strict inequality imply termination.
Use \(\epsilon_i=\epsilon_0t_i\).

At node \(i\) let \([L_i,U_i]=[y_i-\eta,y_i+\eta]\cap[0,1]\).
Fit \(q=1+\sum_{j=1}^r q_jt^j\), \(\sum|q_j|\le1/2\); write
\(P\) in the Chebyshev basis on \([a_r,1]\) with all coefficients in
\([-4,4]\). Require \(0\le P(0)\le1\) and
\begin{equation}\label{constraints}
 L_iq(t_i)\le P(t_i)\le U_iq(t_i).
\end{equation}
The truth is feasible. In fact \(1/2\le q\le3/2\) on \([0,1]\), and
\(0\le P\le3/2\) there because \(f\) is a probability. The cosine integral
for Chebyshev coefficients bounds their moduli by \(3\). With absolute values
linearized, minimizing and maximizing \(P(0)\) on this compact set are linear
programs. The positive-denominator constraints~\eqref{constraints} are the
familiar rational interval constraints of~\cite{scv,cuyt}.

Take any two feasible pairs and form \(H_*=P_1q_2-P_2q_1\).
At a node its modulus is at most \((3/2)^2(2\eta)\).
Its degree is at most \(2r\), so interpolation gives
\[
 |P_1(0)-P_2(0)|=|H_*(0)|\le(9/2)\Lambda\eta\le9\eta .
\]
The same estimate holds for the two extremizers. This proves stability of the
intercept, not of poles or coefficients. An empty feasible set produces no estimate.
\end{proof}
Figure~\ref{fig:interval} shows the intercept intervals in four finite examples.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.35cm,y=.42cm,font=\small,line cap=round]
 \node[fighead,anchor=east] at (-1.85,4.95) {Degree, detector};
 \node[fighead,anchor=west] at (-1.5,4.95) {Feasible intercept relative to its true value};
 \foreach \i in {-1,0,1,2}{\draw[black!19] (\i,-.23)--(\i,4.32);}
 \draw[ink,densely dashed] (0,-.25)--(0,4.4);
 \input{figures/interval-data}
 \draw[thin,black!58] (-1.5,-.25)--(2.5,-.25);
 \foreach \i in {-1,0,1,2}{\node[below,font=\scriptsize] at (\i,-.27) {$\i$};}
 \node at (.5,-2.12) {Offset from $F_v(w)$ in units of $\eta$};
\end{tikzpicture}
\caption{Exact extrema of the intercept program for four driven fixtures. Bar endpoints are the minimum and maximum feasible intercepts, plotted after subtracting the true intercept and dividing by $\eta$. All four contain the truth (dashed line). Here $\eta=10^{-5}$ is a deterministic reading-error bound, not a standard deviation. The four driven records indexed by $(r,o)$ in the accompanying supplement give the rate matrices, gates, perturbed readings and rational optimality certificates.}\label{fig:interval}
\end{figure}
\section{Error propagation and the snapshot theorem}\label{stable}
For each nonroot assume that the supplied context has
\(c_v\ge p>0\), \(\|\alpha_v-\beta_v\|_\infty\ge\kappa>0\).
At the root assume that the \(d_o+1\) \emph{limiting} readings in \eqref{root} are at least \(p\).
These are quantitative promises, not consequences of biconnectivity or of an
observed good fit. In particular, Lemma~\ref{visible} does not find cheap
well-conditioned contexts.

\begin{lemma}[A mixed local design]\label{mixed}
At a nonroot vertex of degree \(d\), \(3d\) profile evaluations, each with
absolute error at most \(\nu\le p\kappa/16\), recover the normalized forms with
componentwise errors at most \(30000\nu/(p\kappa)\).
\end{lemma}
\begin{proof}
Read \(y(w)\) at \(\one,\one+e_i,\one+2e_i\) for every \(i\), with a single
reading at \(\one\). Choose an anchor \(j\in\operatorname*{arg\,max}_i |y(\one+e_i)-y(\one)|\)
and read \(\one+e_j+e_i\) for all \(i\ne j\). Put \(\Delta=\alpha-\beta\) and
\(\kappa_v=\|\Delta\|_\infty\). True one-coordinate differences are
\(c\Delta_i/(1+\beta_i)\); choosing with the noisy readings loses at most
\(4\nu\), so \(|\Delta_j|\ge\kappa_v/4\).
Fit numerator \(u\), denominator \(b_0\) by minimizing \(s\) subject to
\[
 0\le u_i\le(b_0)_i,\quad b_0\ge0,\quad \one\cdot b_0=1,\qquad
 |u\cdot w-y(w)b_0\cdot w|\le s
\]
at the selected settings. The physical pair \((c\alpha,\beta)\) satisfies
\(c\alpha_i\le\beta_i\) from \eqref{profile} and gives \(s\le3\nu\).
Thus the fitted response differs from the true response by at most \(4\nu\)
on the design. Its value \(\hat c=\sum u_i\) at the base is within \(4\nu\)
of \(c\), hence positive. Set \(\hat\alpha=u/\hat c,\ \hat\beta=b_0\).
Normalized responses differ by at most \(32\nu/p\):
both true and fitted normalized linear-form ratios are at most 3,
and \(\hat c\ge 3p/4\).

Write \(h=\hat\alpha-\alpha,\ k=\hat\beta-\beta,\ s'=h-k\), \(w=\one+z\).
After multiplying by the two denominators (both at most 3), the cross-difference
\[
 P(z)=-s'\cdot z+(\Delta\cdot z)(k\cdot z)-(s'\cdot z)(\beta\cdot z)
\]
has modulus at most \(e=288\nu/p\). The two evaluations at \(e_i,2e_i\)
bound \(|s'_i|\le5e/2\) and \(|\Delta_i k_i-s'_i\beta_i|\le3e/2\).
Thus \(|k_j|\le4e/|\Delta_j|\). The mixed evaluation minus the two individual
evaluations gives
\[
 |\Delta_j k_i+\Delta_i k_j-s'_j\beta_i-s'_i\beta_j|\le3e .
\]
Using \(|\Delta_i|\le4|\Delta_j|\), \(\beta_j+\beta_i\le1\) for \(i\ne j\) yields
\(|k_i|\le86e/\kappa,\ |h_i|\le90e/\kappa\). This proves the claim,
and gives exact recovery when \(\nu=0\).
\end{proof}

Set \(a_*=a/(Db)\), so every positive branching probability and every ratio
of row clocks is at least \(a_*\). For use in an explicit bound put
\begin{align}
 L_\alpha&=10^7 Dn/(p^2\kappa a_*^2),&
 L_k&=400nL_\alpha/(p\kappa a_*^3),\nonumber\\
 Z&=(8n\log(1/a_*)+4)/a_* .\label{const}
\end{align}
\begin{theorem}[Conditional reconstruction at fixed range]\label{sample}
Under the foregoing promises all commands can be kept in
\([1/C_0,C_0]\), \(C_0=\max\{H,64(D-1)^3\bar B\}\). Put
\[
 S=\sum_{v\ne o}3d_v(2d_v-1)+(d_o+1)(2d_o-1)
 \le(2D-1)(6m-2d_o+1).
\]
For \(0<\delta<1\), at each of these \(S\) settings take
\(N=\lceil13\nu^{-2}\log(2S/\delta)\rceil\) independent stationary binary
snapshots. With probability at least \(1-\delta\), the relative error of every
positive \(k_{ij}/r_o\) is at most \(h\) if
\[
 0<\nu\le\min\{a_*^2\kappa/(100nL_\alpha),\ h/L_k\}.
\]
Alternatively the absolute error of the baseline entropy per jump is at most \(h\)
if \(0<\nu\le\min\{a_* /(8nL_\alpha),\ h/(Z L_\alpha)\}\).
For the supplied access parameters, the control radius depends on neither \(h\) nor \(\delta\). The count is for
a total of \(SN\) snapshots, not the time to obtain them.
\end{theorem}
\begin{proof}
Choose \(\eta=\nu/5\). Hoeffding's bound for Bernoulli means and a union bound
give simultaneous gate errors at most \(\eta\). For settings chosen after an
anchor is selected, apply the same bound conditionally on the preceding data
using fresh samples. The center of each interval in Theorem~\ref{lp} has error
at most \(4.5\eta<\nu\). Multiplication by \(w_j\in[1,3]\) does not reduce
the minimum gate or push any incident multiplier above \(3/(4r\bar B)\);
unmodified hidden controls obey the stated bound.

We detail propagation, as a bound on intercept errors alone does not imply a
stable rate inverse. If branching entries on a known support have absolute
errors at most \(e\), each positive entry changes by a factor \(1\pm e/a_*\).
The tree formula on a deleted graph compares a product of \(n-2\) entries
and its normalizing sum. For \(ne/a_*\le1/8\), the resulting relative errors
of \(W_i\) and \(W_i\alpha_{iv}\) are at most \(8ne/a_*\).
Indeed the ratio is trapped by products of \(1+e/a_*\) and
\((1-e/a_*)^{-1}\) and their reciprocals, with at most \(2n\) factors.
Fixed hidden multipliers cancel from the comparison.

First take \(e=30000\nu/(p\kappa)\) from Lemma~\ref{mixed}.
At the root \(\sum A_j^o\le1,\ A^o\cdot w\le2\) for the base and its
single increments. Writing \(H\) as in \eqref{root}, its error there is at most
\[
 \zeta=2(8ne/a_*)/p+8\nu/p^2.
\]
For example, separate the relative error of \(A^o\cdot w\) times
\((1/F_o-1)\) and the error in \(1/F_o\) times its estimated dot product.
The differences estimating \(K_o k_{oj}\) each have error at most \(2\zeta\);
their true sum \(K_o r_o\) is at least \(a_*\). Normalizing them gives
componentwise root-row error at most \(8D\zeta/a_*\) provided the sum of the
estimated differences is at least \(a_*/2\). Indeed the sum has error at most
\(2D\zeta\). Substitution in~\eqref{const}, under \emph{either} budget, gives
\(8D\zeta/a_*\le L_\alpha\nu\le a_*/(8n)\).
Consequently \(2D\zeta<a_*/2\), and the error \(2\zeta\) of each difference
is smaller than its true value \(K_o k_{oj}\ge a_*^2\).
Normalization therefore produces a positive root branching row.
All branching rows, and the already fitted nonroot denominators, now have
componentwise error bounded by \(e'=L_\alpha\nu\).

For the rate claim use the stricter \(\nu\) bound and in \eqref{clock} choose a
coordinate with largest estimated contrast. Its estimated contrast has modulus
at least \(\kappa-2e'\ge\kappa/2\); the chosen true contrast is nonzero.
One has \(a_*\le D_v\le2/a_*\) and \(W_o\ge p a_*\), the latter from
\(c_v\le\rho_o=W_o/(r_oK_v)\). Set \(s_0=8ne'/a_*\).
The relative errors in \(A_j^v,B_v,W_o\) are at most \(s_0\) by the tree bound.
The numerator \(B_v\alpha_{vj}-A^v_j\) has absolute error at most \(2s_0+e'(1+s_0)\).
The error from the denominator perturbation before division is at most
\(2e'D_v\le4e'/a_*\). Thus division by the estimated contrast gives
\[
 |\hat D_v-D_v|\le 45ne'/(a_*\kappa).
\]
In particular \(|\hat D_v/D_v-1|\le45ne'/(a_*^2\kappa)\le0.45\).
For the relative rate use the product of \(\hat c_v/c_v,\ \hat D_v/D_v,\
W_o/\hat W_o,\ \hat\alpha_{vj}/\alpha_{vj}\); their relative errors are at most
\(4\nu/p,\ 45ne'/(a_*^2\kappa),\ s_0/(1-s_0),\ e'/a_*\) respectively.
All four errors are at most \(1/2\). Telescoping the product therefore bounds
its error by \((3/2)^3\) times their sum, which is at most \(L_k\nu\)
after this factor is included. Root rates use the root branching bound
alone. These constants favor explicitness over efficiency.

For entropy let \(z\alpha=z,\ z\one=1\) for the embedded chain. Baseline
stationary flow divided by activity is \(z_i\alpha_{ij}\); terms involving
\(\log z_i-\log z_j\) vanish on summing by stationarity. Hence
\[
 \E=\sum_{ij:\,i\sim j} z_i\alpha_{ij}\log(\alpha_{ij}/\alpha_{ji}).
\]
Each jump-flow log error is at most \(4ne'/a_*\) by the tree product comparison,
so the sum of absolute flow errors is at most \(8ne'/a_*\).
The direct error in a log branching ratio is at most \(4e'/a_*\); true log
ratios have modulus at most \(\log(1/a_*)\). This gives
\(|\hat\E-\E|\le Ze'\) without clock reconstruction.
\end{proof}

\paragraph{Nonvacuous access and the accuracy exponent.}
On an \(n\)-cycle with forward rates \(q=e^{A/n}\), reverse rates 1 and fixed
\(A>0\), choose all hidden controls equal to one. After a deletion the remaining
path has stationary weights \(\rho_i=(q-1)q^{i-1}/(q^{n-1}-1)\),
\(1\le i<n\). They are uniformly comparable to \(1/n\) with constants depending
on \(A\); comparison of conductances and variances with the uniform reflecting
path gives a gap of order at least \(n^{-2}\). Hence \(T=O_A(n^2\log n)\).
Equation~\eqref{profile} gives \(p\asymp_A1/n\); the difference in one
normalized coordinate of the linear forms has modulus
\[
 \frac{\rho_1(q^n-1)}{(q+1)(q+1+\rho_1+q\rho_{n-1})}\asymp_A 1/n .
\]
Theorem~\ref{sample} now gives \(C_0=O_A(n^2\log n)\). For \(0<h\le1\)
its sufficient \emph{total} counts are \(O_A(h^{-2}n^{15}\log(n/\delta))\)
for rates and \(O_A(h^{-2}n^{11}\log(n/\delta))\) for absolute entropy.
This is an example of the general unknown-generator bound, not an efficient
estimator for a cycle already known to have just one parameter. Here the
entropy itself vanishes as \(A^2/(2n^2)\).

The exponent \(h^{-2}\) in snapshot precision admits a usual two-point check.
Change only the root row clock by \(1+\theta\). At any control the root
occupancy \(p_0\) changes to \(q_0=p_0/[1+\theta(1-p_0)]\), giving
\(\chi^2(\operatorname{Ber}p_0\|\operatorname{Ber}q_0)
=\theta^2 p_0(1-p_0)/(1+\theta)\le\theta^2/4\) for \(\theta>0\).
All nonroot normalized rates change by \(1/(1+\theta)\). For small \(h\),
\(\theta=4h\) separates the two relative-error neighborhoods. This change has
no entropy signal. For entropy use instead the homogeneous triangle with
clockwise rate \(q=2\) versus \(2+\theta\) and reverse rate 1.
Here \(\E(q)=(q-1)\log q/(q+1)\) has derivative at least \(1/6\) on \([2,3]\).
Every controlled rooted-tree weight changes by a factor between 1 and
\((1+\theta/2)^2\); normalized likelihood ratios therefore differ from 1 by
at most \((1+\theta/2)^2-1\) in either direction. Even a full-label snapshot has
KL divergence at most \(25\theta^2/16\) when \(\theta\le1\).
With \(\theta=18h\), the two entropies are separated by more than \(2h\).
The adaptive testing argument below gives the claimed exponent in both
examples, not matching dependence on the other parameters.

\section{A known pair with a sharp control--sample tradeoff}\label{hard}
Take triangles \(0\to1\to2\to0\) and \(0\to3\to4\to0\).
For each triangle, take the forward direction along its listed cycle.
The forward/reverse rates are \((3s,s)\) on the first, with \(s=1\) or \(2\), and \((2,1)\) on the second.
Connect \(v_0=1\) to \(v_{2L}=3\) by a new path, \(L\ge1\);
right/left rates are \((1/2,1)\) on the left half, \((1,1/2)\) on the
right half. The two values of \(s\) specify the competing hypotheses. The graph has \(2L+4\) states,
maximum degree four and rates in \([1/2,6]\). Deleting \(0\) leaves the new
path between the triangles; deleting any other vertex leaves a route through
\(0\) between the remaining core vertices, with any path fragments still
attached. Thus the graph is biconnected.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,line join=round,line cap=round]
 \begin{scope}[shift={(0,0)}]
  \node[fighead,anchor=west] at (-.52,2.94) {Two driven triangles};
  \coordinate (z) at (1.57,.69); \coordinate (a) at (0,1.50);
  \coordinate (b) at (.12,-.09); \coordinate (c) at (3.13,1.50);
  \coordinate (d) at (3.02,-.09);
  \draw[ink,line width=1.2pt] (z)--(a)--(b)--(z);
  \draw[gate,line width=1.2pt] (z)--(c)--(d)--(z);
  \draw[black!68] (a)--(.39,1.99)--(1.03,1.99) (2.1,1.99)--(2.75,1.99)--(c);
  \draw[black!68,densely dotted] (1.03,1.99)--(2.1,1.99);
  \node[fill=white,inner sep=1pt,font=\scriptsize] at (1.57,1.99) {$2L$};
  \foreach \id/\loc in {1/a,2/b,3/c,4/d} {\node[state] at (\loc) {$\id$};}
  \node[detector] at (z) {$0$};
  \node[font=\scriptsize] at (.32,-.64) {$(3s,s)$};
  \node[font=\scriptsize] at (2.85,-.64) {$(2,1)$};
 \end{scope}
 \begin{scope}[shift={(5.28cm,0)},x=1.36cm,y=.79cm]
  \node[fighead,anchor=west] at (-.46,3.72) {Binary signal $f_1-f_2$};
  \foreach \i/\lab in {0/{10^{-5}},1/{10^{-4}},2/{10^{-3}},3/{10^{-2}}}{
     \draw[black!18] (-.12,\i)--(2.18,\i);
     \node[left,font=\scriptsize] at (-.13,\i) {$\lab$};}
  \input{figures/signal-data}
  \foreach \i/\lab in {0/{1.1},1/{2},2/{4}}{\node[below,font=\scriptsize] at (\i,-.06) {$\lab$};}
  \node[font=\scriptsize] at (1,-.85) {Control radius $C$};
  \fill[ink] (2.73,2.3) circle(2pt); \node[right,font=\scriptsize] at (2.84,2.3) {$L=1$};
  \draw[gate,line width=.95pt] (2.73,1.52) circle(2.3pt); \node[right,font=\scriptsize] at (2.84,1.52) {$L=2$};
  \node[rectangle,minimum size=4pt,inner sep=0pt,fill=black!72] at (2.73,.74) {}; \node[right,font=\scriptsize] at (2.84,.74) {$L=4$};
 \end{scope}
\end{tikzpicture}
\caption{Left: the biased connector has $2L$ edges and restores biconnectivity. The rate pairs are ordered forward along $0\to1\to2\to0$ and $0\to3\to4\to0$, then reverse. Only the left triangle changes clock; the filled state is the detector. Right: exact differences in its stationary probability for the matching binary experiment, at nine fixed $(L,C)$ settings. The vertical scale is logarithmic. These differences are signals for this known pair, not measured sample costs.}\label{graph}
\end{figure}

\begin{samepage}Write \(M_*(L,C)\) for the minimum worst-case fixed number of independent
stationary snapshots needed for a test with error at most \(1/3\) under either
hypothesis. A policy may choose each symmetric control adaptively in \([1/C,C]\).\par\end{samepage}
\begin{theorem}[The two-clock frontier]\label{frontier}
For the pair above, full state labels and the binary detector at \(0\) have the
same order of sample cost. With absolute comparison constants, for all \(C>1\),
\begin{equation}\label{trade}
 M_*(L,C)\asymp\max\left\{1,\frac{4^L}{C^4\min(C^2-1,1)^2}\right\}.
\end{equation}
At \(C=1\) no number suffices. The two baseline entropies per jump differ by
more than \(0.05\). For each fixed \(C\ge1\), the additive-reversiblization gaps of all admissible
full generators have a common positive lower bound, independent of \(L\)
but allowed to depend on \(C\). Setting every control to \(1/C\) rescales every gap by \(1/C\).
\end{theorem}
\paragraph{Elimination and thermodynamics.}
Define \(w_j=2^{-\min(j,2L-j)}\) and conductances
\(c_j=x_j2^{-\min(j+1,2L-j)}\), \(0\le j<2L\).
Current conservation along the path gives
\begin{align}
 R_x&=\sum_{j=0}^{2L-1}c_j^{-1},\qquad g=1/R_x,\qquad
 h_j=R_x^{-1}\sum_{i<j}c_i^{-1},\nonumber\\
 J&=g(p_1-p_3),\qquad
 p_{v_j}=w_j[(1-h_j)p_1+h_jp_3].\label{path}
\end{align}
Indeed \(c_j(p_{v_j}/w_j-p_{v_{j+1}}/w_{j+1})\) is constant.
The five-state core thus acquires a symmetric edge \(1\leftrightarrow3\) of
rate \(g\); restore internal mass using \eqref{path}. The unit-control
resistance is \(R_L=2^{L+2}-4\), and \(g\le C/R_L\).
Put \(z=2^{-L}\); the total internal reference mass is \(2-3z\).
At unit controls both laws have weights one in the core and \(w_j\) on the path,
normalized by \(7-3z\). The path is reversible; its unnormalized activity is
\(4(1-z)\). The triangle activities are \(12s,9\) and their entropy production
rates in the same normalization are \(6s\log3,3\log2\). Therefore
\[
 \E_s=\frac{6s\log3+3\log2}{12s+13-4z},\qquad
 \E_2-\E_1\ \ge\ \frac{6(11\log3-6\log2)}{925}>0.05 .
\]
At baseline all dissipative edges are in the core; a controlled connector can carry current. Multiplying a whole triangle's rates
leaves every cycle affinity unchanged in these two models. At \(C=1\) the
stationary laws coincide exactly.

\paragraph{Full-network gap.}
As reference take the same path and unit rates in both directions on every
core edge. Its stationary law \(\mu\) is the common baseline law.
Drop one path edge at the midpoint for the form comparison, leaving two
geometrically weighted arms anchored at 1 and 3. On either arm of length \(k\),
put \(\rho=1/2,\ H_0=(1-\sqrt\rho)^{-2}\). Convolution of
\(\rho^{i/2}(f_i-f_{i-1})\) with \((\rho^{j/2})_{j\ge0}\), followed by
Young's inequality, gives
\[
 \sum_{j=1}^k\rho^j(f_j-f_{\rm anchor})^2
 \le H_0\sum_{j=1}^k\rho^j(f_j-f_{j-1})^2 .
\]
Each arm has mass less than one in unnormalized units. Bound deviations from
\(f_0\) by twice the squared arm deviation plus twice the squared anchor
deviation. Each of the other four core vertices connects directly to \(0\).
Thus \(\Var_\mu f\le \max(3,2H_0)\mathcal D_{\rm ref}(f)\) for the full
reference form. On the reduced core, rerooting a tree changes its weight by
a product of at most four directional ratios of modulus at most 3
(the added symmetric edge has ratio 1). Hence any two stationary core weights
are within a factor 81, uniformly in \(s,g,x\). Equation~\eqref{path} and
normalization compare the full stationary law with \(\mu\) above and below
by absolute factors. For fixed \(C\) all existing directed rates are bounded
below by \(1/C\) times the corresponding reference rates. Comparing
\(\frac12\sum_{ij}\pi_i k_{ij}^x(f_i-f_j)^2\) and the variance proves a
positive full additive gap uniformly in \(L\). The midpoint has mass of
order \(2^{-L}\), so the gap estimate alone gives no size-independent
worst-start mixing bound.

Deleting \(0\), in contrast, leaves a reversible tree with weights
\(1,3,1,2\) on \(1,2,3,4\) and \(w_j\) along the path.
A test function taking 0 on the first core pair and 1 on the second and
interpolating harmonically along the path has unnormalized energy \(g\).
Writing \(m_i\) for the unnormalized weights, the variance in the same units is
\((\sum_i m_i)^{-1}\sum_{i<j}m_im_j(f_i-f_j)^2\).
The two endpoint groups alone contribute at least \(4\cdot3/9\), since
\(\sum_i m_i=9-3z\le9\). The deleted gap is therefore at most \(3g/4\).
Poor deleted conditioning is consistent with fast relaxation on the full graph.
\paragraph{Information bound for arbitrary adaptive interventions.}
At \(g=0\), anchor each core stationary vector by \(q_0=1\).
Both balance equations at vertices 1 and 2 have every term multiplied by \(s\), so the anchored vectors for the two hypotheses coincide
for every core control. The missing equation at \(0\) follows by row sums.
At \(g>0\) compare each normalized core law with its \(g=0\) value.
The latter core has all positive stationary masses at least \(1/405\) by
the tree comparison above. Its stationary Dirichlet form dominates
\((405 C)^{-1}\sum_{i=1}^4(f_i-f_0)^2\) using the four edges to \(0\);
the variance is bounded by that sum. Thus its additive gap is at least
\(1/(405C)\), and the zero-mass group-inverse bound is \(O(C)\).
For \(Q_g=Q_0+gR'\) the finite response identity
\(\pi_g-\pi_0=-g\pi_g R'Q_0^\#\) has
\(\|R'\|_\infty=2\). Returning to anchored vectors costs only an absolute
factor. Together with the uniform core mass ratios this bounds the difference
of the two anchored core vectors by \(O(\min(1,Cg))\). By \eqref{path} the
same pointwise \emph{relative} bound holds after restoring the internal
vertices and normalizing, since their weights are positive interpolants with
the same coefficients under both hypotheses. In particular
\[
 \KL(\pi_1^x\|\pi_2^x)\le \sum_i\frac{(\pi_1^x(i)-\pi_2^x(i))^2}{\pi_2^x(i)}
 \ \lesssim\ \min(1,C^4 4^{-L}).
\]

For \(1<C<\sqrt2\) let \(d(c,g)\) be the difference between anchored core
vectors with six core controls \(c\). It is rational analytic on the fixed
compact box \(c\in[1/2,2]^6,\ g\in[0,1]\), since the original five-state
core stays irreducible. We have \(d(c,0)=0\) for all \(c\) and \(d(\one,g)=0\)
since both cores have uniform stationary law at unit core controls.
Integrate the mixed derivative first in \(g\) and then along the segment from
\(\one\) to \(c\). Its bound on this fixed box is absolute, independent of
\(L,C\), so \(\|d(c,g)\|_\infty\lesssim g(C-1)\). Our \(g\le C/R_L\)
lies inside the box. Propagation to the path and the same chi-square inequality
give an upper bound \(O(C^4 4^{-L}\min(C^2-1,1)^2)\) on one-snapshot KL
throughout this regime.

Augment the transcript with the policy's random seed, whose law is the same
under both hypotheses. Given this seed and a past label history the next control
is identical under the two conditional laws, and the fresh sample has the
corresponding controlled stationary law. The KL chain rule sums the
one-snapshot upper bounds; discarding the seed cannot increase KL.
A test with both errors at most \(1/3\) requires total variation distance
at least \(1/3\), hence total KL at least \(2/9\) by Pinsker's inequality.
No zero-snapshot test works. This proves the lower bound in~\eqref{trade}
even for complete labels. At fixed \(C>1\) the one-snapshot pointwise likelihood ratios
differ from one by \(O_C(2^{-L})\), including on the rare midpoint.

\paragraph{Matching binary experiment.}
Choose every path control equal to \(C\), every core control \(1/C\), except
\(x_{01}=t/C\), where \(t=1+\omega,\ \omega=\min(C^2-1,1)\).
These settings are admissible. In units scaled by the common core factor
\(1/C\), the extra conductance is \(G=C^2/R_L\).
Figure~\ref{graph} shows the signal at three radii. To compute it, anchor \(q_0=1\). With the path removed and its
effective edge retained, the remaining four balance equations are
\begin{align*}
 (st+3s+G)q_1&=3st+sq_2+Gq_3,&
 4s q_2&=s+3s q_1,\\
 (3+G)q_3&=2+q_4+Gq_1,&
 3q_4&=1+2q_3.
\end{align*}
For this symmetric path design, its internal mass is
\((1-3z/2)(q_1+q_3)\) by reflection in~\eqref{path}. Substitute the four
solutions in \(f_s^{-1}=1+\sum_{i=1}^4q_i+(1-3z/2)(q_1+q_3)\). Writing
\begin{align*}
 D_1&=[(214-108z)t+255-93z]G+(350-168z)t+287-105z,\\
 D_2&=[(214-108z)t+157-51z]G+(350-168z)t+287-105z,
\end{align*}
one obtains \(f_1=(12Gt+55G+28t+63)/D_1\) and
\(f_2=(12Gt+41G+28t+63)/D_2\). Their difference factors as
\[
 f_1-f_2=\frac{28G(t-1)[(65-36z)G+77-42z]}{D_1D_2}.
\]
For \(0<z\le1/2,\ 1\le t\le2\), the denominator is bounded by
\(2625240\max(1,G)^2\) by setting \(z=0,t=2\) and bounding each affine factor
at \(G=1\) times \(\max(1,G)\). The numerator is at least
\(1316\,\omega G\max(1,G)\). Thus thresholding the empirical binary mean midway
between the two known probabilities, using Hoeffding, costs
\(O(\omega^{-2}\max(1,G^{-2}))\) snapshots. If \(\omega<1\), then \(G\le1/2\);
otherwise \(\omega=1\). Since \(R_L\asymp2^L\), this proves~\eqref{trade}.
Reporting the entropy of the selected hypothesis turns testing into estimation.
Conversely, for any absolute tolerance strictly below half the entropy difference,
an accurate estimate identifies the nearer hypothesized value. This conclusion is for
the pair, not a matching bound for arbitrary rate vectors.

\section{Interpretation and checks}
The resource distinction can be seen from the strong-control experiment alone.
A radius of order \(2^{L/2}\) gives a constant-order snapshot count on the pair,
but it also slows the core rates by \(1/C\); the holding time at vertex 2 is
of order \(C\). No constant elapsed-time protocol follows. At the other extreme
the factor \((C^2-1)^{-2}\) records the additional loss as interventions vanish.
Neither effect follows from the full-chain gap alone.

The intercept programs estimate a functional even if their coefficients are
not unique. Their interval is conditional on the physical bounds. In the
opening triangle, setting \(\gamma=10^{-12}\) makes the true deleted
zero-mass norm \(1/(2\gamma)\). Pretending \(\bar B=1\) instead places the
three positive gates on the flat part near \(2/5\). A nonempty interval
can then miss \(2/7\). This failure violates the assumed deleted-relaxation bound, not the interval theorem.
At equilibrium, an exactly estimated intercept
does not supply a nonzero local contrast.

Exact rational finite checks compare 108 full stationary solutions with the
normalized resolvent on 36 vertex settings, 20 rational node grids with
\(\Lambda\le2\), and 20 primal/dual extrema for ten interval fixtures
(six constant and four driven). The two-clock signal was also checked as a
symbolic rational identity and against full generators at \(L=1,2,4\).
These checks do not replace the uniform arguments. In numerical tests an
ordinary floating-point optimizer failed on a noiseless wheel setting (vertex degree six, rational degree at most five) at \(10^{-10}\) tolerance. For a triangle, five-cycle and diamond we used ten independent binomial trials per graph at each of \(10^4\) and \(10^8\) snapshots per setting. All recorded intercept intervals covered their targets, but complete positive outputs numbered only \(9,3,0\) at the smaller budget and \(10,10,10\) at the larger. A positive output means all branching probabilities on the support and all relative clocks were recovered as positive, not that a rate-error target was met. The supplement's \texttt{README.md} identifies the complete fixtures, seeds, replay commands and trial records. The conservative sufficient relative-rate budgets in the tested examples at \(h=0.01\) were of order \(10^{46}\)--\(10^{61}\)
total snapshots. The theorem is not an instrument-performance estimate.

Unknown support, unresolved parallel channels, asymmetric or coupled actuators,
time-correlated snapshots and unvalidated coarse graining change the inverse
problem. The access theorem does not find favorable contexts, certify them
from its own fit, or recover an absolute entropy-production rate. An
accuracy-independent \emph{range} does not make actuator calibration,
numerical precision, drift, preparation or equilibration free.
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.
\end{document}